\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[a4paper,hmargin=28mm,vmargin=26mm]{geometry}
\usepackage{xcolor}
\usepackage[pdfencoding=auto,colorlinks=true,linkcolor=black,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={The four-generator restricted Burnside group of exponent five},
pdfauthor={Xulei Sun and Ruiyang Hu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbf F_5}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\word}[1]{\mathtt{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title{The four-generator restricted Burnside group\\of exponent five}
\author{Xulei Sun\thanks{Yale University, \texttt{xulei.sun@yale.edu}.}
\and Ruiyang Hu\thanks{Shanghai Jiao Tong University, \texttt{huruiyang@sjtu.edu.cn}.}}
\date{\today}
\begin{document}
\maketitle
\begin{abstract}
We prove that the largest finite four-generator group of exponent
five has order \(5^{85380}\) and nilpotency class \(20\), and we
determine the dimensions of all its lower central factors. Previously
the class was known to lie between \(17\) and \(24\). The associated Lie
ring is the Lie algebra over \(\F\) on four generators defined by the
multilinear identities \(K_5\) and \(K_9\). The upper bound is a
calculation in this Lie algebra, in which new relations are obtained
by applying derivations to known ones. For the lower bound we
construct finite groups of exponent five as affine groups over
quotients of a truncated free associative algebra. The exponent law
in these groups reduces to a finite system of linear equations, which
we verify. Linear functionals read off from these groups show that
the top lower central factor has dimension \(20\). Pulling them back
along derivations and changes of generators then proves independence
in every lower weight. The proof depends on finite computations over
\(\F\). The order and the class have also been verified by a formal
proof in Lean.
\end{abstract}

\section{Introduction}

Write \(R(d,5)\) for the largest finite quotient of the free Burnside
group \(B(d,5)\). Higman proved the restricted Burnside conjecture for
exponent five \cite{Higman}. Kostrikin proved it for all prime
exponents \cite{Kostrikin}.

Havas, Wall and Wamsley \cite{HWW} found that \(R(2,5)\) has order
\(5^{34}\) and class \(12\). In rank three, Havas, Newman and Vaughan-Lee
\cite[\S6]{HNVL} computed a Lie algebra of dimension \(2282\) and class
\(17\). Vaughan-Lee \cite[Theorems 1 and 2]{VL90} proved that this is the
associated Lie ring of \(R(3,5)\), giving order \(5^{2282}\) and class
\(17\). Newman and O'Brien \cite[\S7]{NO} subsequently obtained a
consistent power-conjugate presentation for \(R(3,5)\) by the
\(p\)-quotient algorithm.

The epimorphism onto \(R(3,5)\) gives a lower bound of \(17\) for the
class in rank four. The bound \(6d\) of Havas, Newman and Vaughan-Lee
\cite[Theorem 2]{HNVL} gives an upper bound of \(24\).
Vaughan-Lee \cite[p.~168]{VL21} recorded that the class of \(R(4,5)\)
was undetermined. We know of no previous determination of its order.

\begin{theorem}\label{thm:main}
The group \(R=R(4,5)\) has order \(5^{85380}\) and nilpotency class \(20\).
Put \(\gamma_1=R\) and \(\gamma_{n+1}=[\gamma_n,R]\).
The factors \(\gamma_n/\gamma_{n+1}\) are elementary abelian of dimensions
\(d_n\) over \(\F\) as follows.
\begin{center}\normalfont\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrrrr@{}}
\toprule
\(n\)&1&2&3&4&5&6&7&8&9&10\\
\(d_n\)&4&6&20&60&152&460&1\,220&3\,100&7\,176&12\,732\\
\midrule
\(n\)&11&12&13&14&15&16&17&18&19&20\\
\(d_n\)&16\,628&15\,686&10\,952&8\,004&4\,660&2\,660&1\,284&408&148&20\\
\bottomrule
\end{tabular*}
\end{center}
\end{theorem}

Sanov \cite{Sanov}
obtained the Engel identity for the associated Lie ring of a group
of prime exponent. Wall \cite{Wall} found a further identity.
Vaughan-Lee \cite[Theorems 1 and 2]{VL85} gave a family \(K_m\) of
multilinear identities and proved that it accounts for all the
multilinear identities common to these Lie rings for a fixed prime.
Write \(W(d,5)\) for the relatively free Lie algebra over \(\F\)
of rank \(d\) subject to \(K_m=0\) for all \(m\geq 5\).
Vaughan-Lee \cite[p.~388]{VL90} conjectured that the natural map to
the associated Lie ring is an isomorphism for all ranks and primes.
We use the notation \(K_m\) at the prime five throughout.

\begin{theorem}\label{thm:Lie}
Let \(\mathfrak f\) be the free Lie algebra over \(\F\) on four
generators. Let \(I\) be the ideal generated by all values of \(K_5\)
and \(K_9\) in \(\mathfrak f\). The natural maps
\[
 \mathfrak f/I \longrightarrow W(4,5) \longrightarrow
 \gr R(4,5)
\]
are isomorphisms of graded Lie algebras.
\end{theorem}

The proof has two halves. For the upper bound we compute a spanning
set of each homogeneous component of \(\mathfrak f/I\), weight by
weight, as in the nilpotent quotient algorithm for graded Lie rings
\cite{HNVL}. Up to weight nine the relations come from the Jacobi
identity, \(K_5\) and \(K_9\). From weight ten on, they come from
applying to the relations of the previous weight the derivations that
replace one generator by a commutator of two generators. These
derivations are induced by endomorphisms of \(R(4,5)\), so they act on
the associated Lie ring as well. The computation ends with a zero
component in weight \(21\) (Section~\ref{sec:upper}).

For the lower bound we need finite groups of exponent five in which
many commutators are visibly nontrivial. We take affine groups over
finite-dimensional algebras over \(\F\). The algebras are truncated
so that a commutator of weight \(n\) acts as a translation, and a
linear functional on the algebra turns this translation into a number. The main task is to
obtain the exponent law without losing these numbers. We reduce it to
a finite set of linear equations on a functional
(Lemma~\ref{lem:sep}) and verify these equations for twelve explicit
functionals (Section~\ref{sec:affine}). This gives the dimension \(20\)
in weight \(20\) directly. The lower weights follow by a descending
induction. Once the factor in weight \(n+1\) is known, the derivations
above carry functionals in weight \(n+1\) to functionals in weight
\(n\). The changes of generators \(x_i\mapsto x_ix_j^t\) turn these into
further functionals in the same weight. Together with a few further
evaluations in affine groups they have full rank (Section~\ref{sec:lower}).

Propositions~\ref{prop:upper}, \ref{prop:scalar}, \ref{prop:top}
and~\ref{prop:descent} use machine calculations for the spanning
bounds, the norm equations, the last-factor pairing and the
remaining ranks, respectively. Section~\ref{sec:verification}
describes a second implementation of the lower checks and their
shared numerical inputs. It also describes the Lean proof of the
order and class. The appendices give the data and replay commands.

\section{The associated Lie ring and its identities}\label{sec:laws}

Let \(F\) be free on \(d\) letters. The group \(B(d,5)\) is \(F/F^5\),
where \(F^5\) is generated by all fifth powers. A normal subgroup of
\(B(d,5)\) of maximal finite index exists by Higman's theorem. Its
intersection with any other normal subgroup of finite index has the
same index, so it is contained in all of them. The quotient \(R(d,5)\)
therefore has the following universal property. Any assignment of the
letters to elements of a finite group satisfying \(x^5=1\) induces a
homomorphism from \(R(d,5)\). In particular all substitutions of words
for the letters induce endomorphisms. Throughout, the exponent law
allows elements of order one.

We use \([g,h]=g^{-1}h^{-1}gh\), \(g^h=h^{-1}gh\), and left-normed
brackets. Put
\[
 L_n(G)=\gamma_n(G)/\gamma_{n+1}(G),\qquad
 \gr G=\bigoplus_{n\geq1}L_n(G).
\]
We recall the construction in \cite[\S1]{VL90}. The inclusion
\([\gamma_i,\gamma_j]\leq\gamma_{i+j}\) follows by induction on \(j\)
from the three subgroup lemma applied to
\(\gamma_i,\gamma_{j-1},G\) modulo \(\gamma_{i+j}\).
The other two iterated brackets are contained in
\([\gamma_{i+j-1},G]\) and \([\gamma_{i+1},\gamma_{j-1}]\).
For normal subgroups the lemma follows by expanding the Hall--Witt
identity
\[
 [[x,y^{-1}],z]^y\, [[y,z^{-1}],x]^z\, [[z,x^{-1}],y]^x=1,
\]
which is verified by cancellation. The product rules
\([xy,z]=[x,z]^y[y,z]\) and \([x,yz]=[x,z][x,y]^z\)
then give a well-defined biadditive bracket \(L_i\times L_j\to L_{i+j}\).
It is alternating. The identity above in weight \(i+j+k\) gives Jacobi.
If \(G\) satisfies \(x^5=1\), each factor is a vector space over \(\F\).
Since \(L_{n+1}=[L_n,L_1]\), any generating tuple of \(G\) gives Lie
generators in degree one.

A finite group satisfying this law is a \(5\)-group by Cauchy's theorem.
A nontrivial finite \(5\)-group has nontrivial centre by the class
equation, so induction on the order gives nilpotence. Thus
\begin{equation}\label{eq:log}
 \log_5 |G|=\sum_{n\geq1}\dim_{\F}L_n(G).
\end{equation}
The associated Lie rings of \(B(d,5)\) and \(R(d,5)\) agree, since
\(B(d,5)/\gamma_n\) is finite: each of its lower central factors is
spanned by finitely many commutators and has exponent dividing five.
The kernel of the map to \(R(d,5)\) is therefore contained in every
\(\gamma_n\).

\subsection{The multilinear identities}

For \(S=\{i_1<\cdots<i_k\}\), let \(uX_S\) denote
\([u,X_{i_1},\ldots,X_{i_k}]\). The empty set acts as the identity.
In the notation of \cite[\S4]{HNVL}, put
\begin{equation}\label{eq:K}
 K_m(X_1,\ldots,X_{m-1},u)=
 \sum_{(S_1,S_2,S_3,S_4)}uX_{S_1}X_{S_2}X_{S_3}X_{S_4}.
\end{equation}
The sum is over ordered partitions of \(\{1,\ldots,m-1\}\)
into four nonempty sets. The labels remain distinct when some
arguments coincide. We give the proof of the identity in a form
that allows different lower central weights.

\begin{lemma}[Vaughan-Lee {\cite[Theorem 1]{VL85}}]\label{lem:K}
If \(G\) satisfies \(x^5=1\), then \(K_m=0\) on \(\gr G\) for
\(m\geq5\).
\end{lemma}
\begin{proof}
By multilinearity take homogeneous arguments. Put
\(\Omega=\{0,1,\ldots,m-1\}\), and choose representatives
\(g_i\in\gamma_{r_i}(G)\) of positive weights \(r_i\), with \(g_0\)
representing \(u\). Write \(r(S)=\sum_{i\in S}r_i\).
In the group of functions from the subsets of \(\Omega\) to \(G\),
write \(e_S(g)(T)=g\) if \(S\subseteq T\), and \(1\) otherwise.
Let \(P\) be generated by \(e_S(\gamma_{r(S)})\) for
\(\varnothing\ne S\subseteq\Omega\). Let \(N\) be generated by
\(e_S(\gamma_{r(S)+1})\) for the same \(S\). The formula
\[
 [e_S(g),e_T(h)]=e_{S\cup T}([g,h])
\]
shows that \(N\) is normal in \(P\). In \(P/N\) two such factors
commute if their sets meet.

We need the implication
\begin{equation}\label{eq:extract}
 e_\Omega(g)\in N\quad\Longrightarrow\quad
 g\in\gamma_{r(\Omega)+1}(G).
\end{equation}
Order all nonempty sets by increasing cardinality, breaking ties
arbitrarily. Every element of \(N\) is an ordered product with one
factor from each of its defining subgroups. In fact each subgroup
normalizes the product of the later subgroups, by the commutator
formula and descending induction on the position. Evaluation at
successive proper subsets shows that all their factors in an
expression for \(e_\Omega(g)\) are trivial. This proves
\eqref{eq:extract}.

In \(P/N\) the factors whose sets contain \(0\) generate an abelian
normal subgroup \(M\). Write it additively. Let \(T_i\) act on the
right on \(M\) by conjugation by \(e_{\{i\}}(g_i)\), for \(i>0\), and
let \(T=T_1\cdots T_{m-1}\). Taking fifth powers of a product of
the conjugating element with an arbitrary element of \(M\) gives
\[
  1+T+T^2+T^3+T^4=(T-1)^4=0
  \quad\text{on }M.
\]
Expand \(T-1\) as a sum of all nonempty ordered subproducts of
the \(T_i-1\), in increasing order of \(i\).
On \(e_S(g)\in M\) the operator \(T_i-1\) gives
\(e_{S\cup\{i\}}([g,g_i])\). It gives zero if \(i\in S\).
Thus on applying \((T-1)^4\) to \(e_{\{0\}}(g_0)\) only disjoint
subsets can contribute.

For \(i>0\), precomposition by \(T'\mapsto T'\setminus\{i\}\)
induces an endomorphism \(\rho_i\) of \(M\). It kills a factor if its
set contains \(i\) and fixes it otherwise. Apply
\(\prod_{i>0}(1-\rho_i)\) to the expansion. The remaining terms are
precisely the ordered partitions in \eqref{eq:K}, with full support
\(\Omega\). Their product belongs to \(N\). Now \eqref{eq:extract}
gives the required identity in degree \(r(\Omega)\).
\end{proof}

For \(m=5\) there are \(24\) terms. Setting all four \(X_i\) equal
gives \(24[u,X,X,X,X]=0\), so \(K_5=0\) implies the 4-Engel
identity. Conversely, inclusion and exclusion on the four labelled
summands of \(X=X_1+\cdots+X_4\) gives \(K_5=0\) from this Engel
identity. For \(K_9\) the number of labelled terms is
\(4^8-4\cdot3^8+6\cdot2^8-4=40824\).

\subsection{Derivations of degree one}\label{sec:derivation}

For a group with four generators \(x_1,\ldots,x_4\) satisfying the
fifth-power law, write \(X_i\) for the image of \(x_i\) in \(L_1\). We also write \(a,b,c,d\) for the letters in this order.
For \(1\leq i\leq4\) and \(1\leq z<y\leq4\) we write \(D_{i;yz}\)
for the derivation of degree one, when it exists, given by
\begin{equation}\label{eq:D}
 D_{i;yz}(X_i)=[X_y,X_z],\qquad D_{i;yz}(X_j)=0\quad(j\ne i).
\end{equation}

\begin{lemma}\label{lem:D}
The \(24\) assignments \eqref{eq:D} define derivations of degree one
on \(\mathfrak f/I\). They also do so on \(\gr G\) if every substitution
of words for the chosen generators induces an endomorphism of \(G\).
\end{lemma}
\begin{proof}
On the free Lie algebra extend the assignments by the derivation
rule. Differentiation of \([u,u]=0\) gives antisymmetry, and
differentiation of a Jacobi sum gives three Jacobi sums.
The same argument applies to every value of the multilinear
polynomials \(K_5,K_9\). Hence \(D_{i;yz}(I)\subseteq I\).

For the group assertion let \(\beta\) replace \(x_i\) by
\(x_i[x_y,x_z]\) and fix the other generators. It acts trivially on
\(L_1\), hence on \(\gr G\). For \(u\in\gamma_j\) put
\(\delta(u)=u^{-1}\beta(u)\in\gamma_{j+1}\).
Since
\[
 \delta(uv)=\delta(u)^v\delta(v),
\]
replacing \(u\) by another representative does not change
\(\delta(u)\bmod\gamma_{j+2}\). The same formula gives additivity on
\(L_j\). If \(v\in\gamma_k\), expand
\([u\delta(u),v\delta(v)]\) using the product rules. Modulo
\(\gamma_{j+k+2}\) its difference from \([u,v]\) is the product of
\([\delta(u),v]\) and \([u,\delta(v)]\). The term involving
both increments has weight at least \(j+k+2\), as do the errors
from conjugating the original bracket by an increment.
This is the derivation rule. The values on \(L_1\) are \eqref{eq:D}.
\end{proof}

\section{An upper bound by Lie products}\label{sec:upper}

Write \(Q=\mathfrak f/I\). The ideal \(I\) is multihomogeneous, since
the defining polynomials are multilinear and their arguments can be
expanded into multihomogeneous components. For a word \(w\), let
\(\wt(w)\) be the vector of its four letter counts. We use \(|\alpha|\)
for the sum of the components of \(\alpha\) and \(e_i\) for the
\(i\)-th unit vector, so that \(e_i\) is the multiweight of the
\(i\)-th letter. The calculations in this section use all
multiweights. In particular we do not use the theorem of
\cite{HNVL} that products in which some letter occurs seven or more
times vanish.

\subsection{Spanning lists and relations}

Start with the ordered list \(\mathcal B_1=(a,b,c,d)\).
A member of \(\mathcal B_j\) denotes both a word and its left-normed
Lie product. Suppose that lists through weight \(n-1\) have been found.
The columns in weight \(n\) are the formal symbols
\begin{equation}\label{eq:columns}
             (p,x),\qquad p\in\mathcal B_{n-1},\quad x\in\mathcal B_1.
\end{equation}
They represent \([p,x]\) and span \(Q_n\), since Jacobi expresses any
Lie product as a linear combination of left-normed products.
Partition these columns by \(\wt(p)+\wt(x)\). Within each part order
them first by \(x\) and then by \(p\). The parts are ordered
lexicographically by the counts of \(d,c,b,a\), in that order.

Each row is a linear combination of the columns which is zero in \(Q_n\).
Use the first nonzero entry as pivot, normalize it to \(1\), and
eliminate over \(\F\). Retain the nonpivot columns in their original
order as \(\mathcal B_n\). Back substitution gives, for every column,
a rule
\begin{equation}\label{eq:rule}
            [p,x]=\sum_{b\in\mathcal B_n}c_{pxb}b .
\end{equation}
For a retained column the right hand side is the corresponding word
with coefficient one. The rules and their left hand sides are kept
even when the right hand side is zero.

For example, the two columns of multiweight \((1,1,0,0)\)
in weight two are \((b,a)\) and \((a,b)\), in that order.
The relation \([b,a]+[a,b]=0\) leaves \((a,b)\) as the word
retained in that part.

At weight two the rows are \((x,x)\) and \((x,y)+(y,x)\) for \(x>y\).
For weights three through nine, order the earlier words by increasing
weight and then by their list order. For a bracket of two words put
\([v,v]=0\), use antisymmetry to put the later word on the left, and
expand a composite right operand by
\begin{equation}\label{eq:jac}
 [v,[p,x]]=[[v,p],x]-[[v,x],p].
\end{equation}
The inner brackets have smaller total weight. For the second outer
bracket the smaller operand has smaller weight than the former right
operand. This gives a terminating recursion, extended linearly.
Use the rules already found for brackets of total weight less than
\(n\). At total weight \(n\) stop at the columns \eqref{eq:columns}.

Insert the Jacobi sums on strictly increasing triples of earlier words
of total weight \(n\). For \(5\le n\le9\) insert \eqref{eq:K} for
\(m=5\), using a nondecreasing list of four earlier words and an
arbitrary initial word \(u\) of the remaining positive weight. At
\(n=9\) also insert \(K_9\) on each nondecreasing list of eight letters
and each initial letter. With repeated arguments one can combine equal
terms before evaluating the brackets, counting with their labelled
multiplicities. These choices need only give valid relations. No
assertion about the span of all specializations of \(K_9\) is needed.

\subsection{Differentiating the rules}

For \(10\le n\le21\) use the rules of weight \(n-1\).
For each \(D=D_{i;yz}\) insert the row
\begin{equation}\label{eq:lift}
 [Dp,x]+\mathbf1_{x=X_i}\bigl([[p,X_y],X_z]-[[p,X_z],X_y]\bigr)
               -\sum_{b\in\mathcal B_{n-1}}c_{pxb}Db .
\end{equation}
Here \(p\in\mathcal B_{n-2}\). Compute \(Db\) by the same formula
for the derivative of the defining bracket of \(b\), using just the
first two terms of \eqref{eq:lift}. The recursion starts at
\eqref{eq:D}, reduces all intermediate products of lower weight and
leaves the last multiplication in the current columns. A row has
multiweight shifted by \(e_y+e_z-e_i\) from that of \([p,x]\), or
vanishes if the letter \(X_i\) is absent. A defining rule produces the
zero row and may be skipped. A rule \([p,x]=0\) can give a nonzero row.

\begin{proposition}\label{prop:upper}
For \(1\le n\le20\), the dimension of \(Q_n\) is at most the number
\(d_n\) in Theorem~\ref{thm:main}. Also \(Q_n=0\) for \(n>20\).
\end{proposition}
\begin{proof}
Inductively, all rules used to expand a row are valid in \(Q\).
The rows through weight nine follow from the Lie axioms and the
definition of \(I\). Lemma~\ref{lem:D} gives \eqref{eq:lift}.
Row reduction therefore gives valid rules at the next weight and
preserves the spanning property.

Table~\ref{tab:upper} records the finite calculation. Its input is
the four ordered letters. In each weight the first numerical column
is \(4|\mathcal B_{n-1}|\). The next two give the rank of the inserted
rows and the number of retained columns. One can check the ranks by
the recursion above, or check just the spanning property by expressing
each difference in \eqref{eq:rule} in terms of the inserted rows.
The latter test suffices for this proposition.
\begin{table}[htbp]
\centering\small
\caption{Reduction of the bracket columns in \(Q\).}\label{tab:upper}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{\qquad\qquad}rrrr@{}}
\toprule
\(n\)&Columns&Rank&Retained&\(n\)&Columns&Rank&Retained\\
\midrule
2&16&10&6&12&66\,512&50\,826&15\,686\\
3&24&4&20&13&62\,744&51\,792&10\,952\\
4&80&20&60&14&43\,808&35\,804&8\,004\\
5&240&88&152&15&32\,016&27\,356&4\,660\\
6&608&148&460&16&18\,640&15\,980&2\,660\\
7&1\,840&620&1\,220&17&10\,640&9\,356&1\,284\\
8&4\,880&1\,780&3\,100&18&5\,136&4\,728&408\\
9&12\,400&5\,224&7\,176&19&1\,632&1\,484&148\\
10&28\,704&15\,972&12\,732&20&592&572&20\\
11&50\,928&34\,300&16\,628&21&80&80&0\\
\bottomrule
\end{tabular*}
\end{table}

The \(341\,520\) columns lie in \(3\,417\) parts, the largest of
width \(2\,144\). Of the \(256\,144\) pivots, \(10\) come from
weight two, \(1\,998\) from Jacobi, \(5\,806\) from \(K_5\), \(80\)
from \(K_9\) and \(248\,250\) from \eqref{eq:lift}. The empty list in
weight \(21\) implies the vanishing of all higher homogeneous
components since \(Q\) is generated in degree one.
\end{proof}

By Lemma~\ref{lem:K} the natural map \(Q\to\gr R\) is onto.
Consequently \(\gamma_{21}(R)=\gamma_{22}(R)\), and nilpotence gives
\(\gamma_{21}(R)=1\). Equation~\eqref{eq:log} gives
\(\log_5|R|\leq85\,380\).

\section{Finite affine groups of exponent five}\label{sec:affine}

Let \(k=\F\). If a group \(H\) of units in a finite-dimensional
\(k\)-algebra \(A\) acts by right multiplication on the additive
group \(A^+\), the affine group has multiplication
\[
               (h,p)(h',p')=(hh',ph'+p').
\]
Its fifth powers are
\[
       (h,p)^5=(h^5,p(1+h+h^2+h^3+h^4)).
\]
Thus it is sufficient to arrange \((h-1)^4=0\) for every \(h\in H\).
The issue is to impose this condition without losing a specified
translation coordinate.

\subsection{A finite test on words}

Fix a vector \(\beta=(\beta_1,\beta_2,\beta_3,\beta_4)\) of nonnegative integers and
put \(n=1+|\beta|\). Denote by \(T_\beta\) the unital free associative
\(k\)-algebra on \(Y_1,\ldots,Y_4\) modulo the monomials whose
multiweight exceeds \(\beta\) in some component and those containing
\(Y_i^4\) as a consecutive factor. Write \(Y_s\) for a monomial and
\(Y_\varnothing=1\). The ideal \(J\) of positive degree satisfies
\(J^n=0\). In \(T_\beta\) put
\[
 E(t)=1+t+3t^2+t^3+4t^4,\qquad
 g_i=E(Y_i),\qquad H_\beta=\langle g_1,g_2,g_3,g_4\rangle.
\]
A zero component of \(\beta\) gives \(g_i=1\) for that letter.

Write \(\mu\colon T_\beta\otimes_k T_\beta\to T_\beta\) for the linear map
\(\mu(u\otimes v)=uv\). Define
\begin{align}
 Z_i&=Y_i\otimes1+1\otimes Y_i+
       3(Y_i^2\otimes Y_i^3+Y_i^3\otimes Y_i^2),\label{eq:Z}\\
 C_s&=Y_s+\mu(Z_s),\qquad
 B_s=C_s+(-1)^{|s|}C_{\rev(s)}.\label{eq:B}
\end{align}
Here \(Z_s\) is the ordered product of the \(Z_i\) in \(s\) and
\(\rev(s)\) denotes reversal. The input \(s\) is a word in the free
monoid. Even when \(Y_s=0\) because \(s\) contains four consecutive
equal letters, the term \(\mu(Z_s)\) must be tested.

\begin{lemma}\label{lem:sep}
Let \(f\colon T_\beta\to k\) be linear. Suppose that
\begin{equation}\label{eq:norm}
             f(B_sY_v)=0
 \quad\text{for every nonempty word \(s\) and every word \(v\)} .
\end{equation}
There is a unital quotient \(A_\beta\) of \(T_\beta\) through which \(f\)
factors and in which the image \(H\) of \(H_\beta\) satisfies
\((h-1)^4=0\) for all \(h\in H\). The corresponding affine group
is finite and satisfies the fifth-power law.
\end{lemma}
\begin{proof}
In \(k[t]/(t^5)\) the polynomial \(E(t)\) has inverse \(E(-t)\)
under multiplication. Also \(E(t)^j=E(jt)\), and its inverse under
substitution about \(1\) is
\[
 \lambda(1+t)=t-t^2/2+t^3/3-t^4/4.
\]
These identities follow by multiplying and discarding terms of
degree at least five. If \(U^5=1\), then \((U-1)^5=0\) and
\(\lambda(U)=-\sum_{j=1}^4j^{-1}U^j\), by expansion.
Apply this to \(U=g_i\otimes g_i\).
In \(E(jY_i)\otimes E(jY_i)\) only total degrees one and five
survive the weighted sum, since
\(\sum_{j=1}^4 j^a\) is zero unless \(4\mid a\), when it is \(-1\).
As \(Y_i^4=0\) and \(1/(2!3!)=3\) in \(k\), this gives
\(\lambda(U)=Z_i\). In particular \(E(Z_i)=g_i\otimes g_i\).

For a positive word in the \(g_i\) with value \(h\), form the product
\(P\) of the corresponding \(E\)'s in free noncommuting variables.
It evaluates to \(h\) on the \(Y_i\), and to \(h\otimes h\) on the
\(Z_i\). Reversing monomials and multiplying by the sign of their
degree sends \(P\) to the analogous expression for \(h^{-1}\).
Consequently the linear combination of \(B_s\) with the nonconstant
coefficients of \(P\) is
\[
 F(h)=1+h+h^{-1}+h^2+h^{-2}.
\]
The omitted constant gives \(4\), and \(1+4=0\) in \(k\).
Positive words suffice since \(g_i^5=1\).
By \eqref{eq:norm}, \(f\) vanishes on the right ideal
\[
                     I_\beta=\sum_{h\in H_\beta} F(h)T_\beta .
\]
For \(g\in H_\beta\) we have \(gF(h)=F(ghg^{-1})g\).
Also \(Y_i=\lambda(g_i)\), so the \(g_i\) generate \(T_\beta\) as an
algebra. Hence \(I_\beta\) is two-sided.
Since \(h^2 F(h)=(h-1)^4\) and \(h\in1+J\), we have \(I_\beta\subseteq J^4\).
The algebra \(A_\beta=T_\beta/I_\beta\) has the required property. The fifth-power
formula proves the last assertion.
\end{proof}

\subsection{The functionals and their verification}\label{sec:scalar}

For each \(\beta\) let
\[
 {\cal A}(\beta)=
 \{\alpha\le \beta:\ \alpha_i\equiv \beta_i\pmod4,\quad
                 \alpha_i=0\ \Longleftrightarrow\ \beta_i=0\}.
\]
Here the inequality is componentwise. We specify \(f\) by giving one
element of \(k\) for each word of each multiweight in \({\cal A}(\beta)\).
It is zero elsewhere. For a fixed multiweight the words are in
lexicographic order \(a<b<c<d\). We include zero entries for the
monomials containing four consecutive equal letters, and check them.
This makes the values a well-defined linear functional on \(T_\beta\).

\begin{proposition}\label{prop:scalar}
The twelve functionals described in Table~\ref{tab:data} and
Appendix~\ref{app:input} satisfy \eqref{eq:norm}.
\end{proposition}
\begin{proof}
Each term in \(Z_i\) contributes either one or five occurrences of
the letter \(i\) across the two tensor factors. Hence a nonzero
contribution to \eqref{eq:norm} requires \(\wt(sv)\in{\cal A}(\beta)\).
In particular only finitely many inputs occur. Write
\[
      N(\alpha)=\frac{|\alpha|!}{\prod_i\alpha_i!}.
\]
For one functional there are \(\sum_{\alpha\in{\cal A}(\beta)}N(\alpha)\)
entries and \(\sum_{\alpha\in{\cal A}(\beta)}|\alpha|N(\alpha)\) equations
before identifying reversed inputs. These are the last two columns of
Table~\ref{tab:data}. The multiplicity column gives the number of
different functionals with the specified \(\beta\).

\begin{table}[htbp]
\centering\small
\caption{The functionals used for the lower bound. The last two counts are per functional.}
\label{tab:data}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cccrr@{}}
\toprule
\(n\)&\(\beta\)&Multiplicity&Entries&Equations\\
\midrule
11&\((3,3,2,2)\)&2&25\,200&252\,000\\
12&\((3,3,3,2)\)&3&92\,400&1\,016\,400\\
12&\((5,5,1,0)\)&1&2\,862&31\,098\\
13&\((3,3,3,3)\)&1&369\,600&4\,435\,200\\
14&\((4,3,3,3)\)&1&1\,201\,200&15\,615\,600\\
16&\((4,4,4,3)\)&1&15\,765\,750&236\,486\,250\\
17&\((5,5,6,0)\)&1&2\,046\,140&32\,624\,080\\
19&\((6,5,4,3)\)&1&517\,970\,040&9\,309\,906\,480\\
20&\((6,6,4,3)\)&1&1\,642\,229\,820&31\,151\,361\,780\\
\bottomrule
\end{tabular*}
\end{table}

The following recursion specifies the calculation of every equation.
Write \(Z_s=\sum_j c_j u_j\otimes z_j\) with monomials \(u_j,z_j\),
and put
\[
 Q_f(p,t,s,v)=\sum_j c_j f(Y_p u_j Y_t z_j Y_v).
\]
For \(s=\varnothing\) this is \(f(Y_{ptv})\). Expanding the first
letter of \eqref{eq:Z} gives
\begin{align}
 Q_f(p,t,xs,v)={}&Q_f(p,tx,s,v)+Q_f(px,t,s,v)\notag\\
                 &+3Q_f(pxx,txxx,s,v)+3Q_f(pxxx,txx,s,v).
 \label{eq:rec}
\end{align}
A term whose multiweight exceeds \(\beta\) is zero. With \(p=t=\varnothing\), add
\(f(Y_{sv})\) to obtain \(f(C_sY_v)\). Pair this value with the
one for the reversed \(s\), using the sign in \eqref{eq:B}.

For a fixed suffix length \(|v|\), compute \eqref{eq:rec} in increasing
order of the length of the third word. At each length, store the
values by \(|t|\) and the address of the concatenation \(ptsv\) in
its multiweight. The remaining length \(|p|\) is determined. The two
longer words on the right are read from a multiweight greater by
\(4e_x\). In a calculation reusing storage, process shorter total
lengths first and move the \(|t|\) index downwards, writing into the
old slot for \(|t|+1\). At the end of each length the slots can be
renumbered. This uses at most
\(\sum_{\alpha\in{\cal A}(\beta)}(1+|\alpha|)N(\alpha)\) field entries
including the input for a fixed functional, apart from indices.

The range check, the check on four consecutive letters and all the
equations passed for each functional. The totals, including
multiplicities, are \(2\,179\,913\,012\) entries and
\(40\,754\,013\,688\) equations. The suffix length runs from \(0\)
to \(n-2\), including both endpoints. Appendix~\ref{app:replay}
gives the computations and their resource requirements.
\end{proof}

\subsection{Translations of commutators}\label{sec:translations}

Choose a letter \(m\), called the marked letter. Map the four generators
to
\begin{equation}\label{eq:mark}
             (g_i,\delta_{im}1)
\end{equation}
in the affine group of Lemma~\ref{lem:sep}, writing \(g_i\) also for
its image. In particular if \(\beta_m=0\) the marked generator is a pure
translation. Write \(P_w\) for the expansion of a left-normed Lie word
in the free associative algebra, with \([u,v]=uv-vu\). Define
\(\partial_m\) on positive-length monomials by
\[
                \partial_m(Y_iY_s)=\mathbf1_{i=m}Y_s
\]
and extend linearly. We apply this operation before passing to a
quotient. In general it need not preserve the ideal defining the
quotient.

\begin{lemma}\label{lem:trans}
Under \eqref{eq:mark} the image of a simple commutator on a word
\(w\) of length \(n=1+|\beta|\) is the pure translation by the image
of \(\partial_m P_w\) in \(A_\beta\). In particular
\begin{equation}\label{eq:read}
                           w\longmapsto f(\partial_m P_w)
\end{equation}
gives the values of a linear functional on \(L_n(R)\). It is zero
on words of multiweight different from \(\beta+e_m\).
\end{lemma}
\begin{proof}
First calculate in \(T_\beta\). Represent \((h,p)\) by the matrix
\(\left(\begin{smallmatrix}h&0\\p&1\end{smallmatrix}\right)\).
Give the difference from the identity filtration degree at least \(j\)
if \(h-1\in J^j\) and \(p\in J^{j-1}\). Degrees add under multiplication
of differences. For matrices \(U,V\) of positive degrees \(i,j\), the
first term of the commutator of \(1+U,1+V\) is \(UV-VU\) modulo degree
\(i+j+1\). This follows by multiplying the difference of the two
products on the left by \((1+U)^{-1}(1+V)^{-1}\).

For a single letter the two leading entries are
\((Y_i,\delta_{im}1)\). Appending \(x\) changes a pair \((z,p)\) of
leading entries into
\[
              (zY_x-Y_xz,\ pY_x-\mathbf1_{x=m}z).
\]
Thus the entries for \(w\) are \(P_w,\partial_m P_w\). In degree \(n\)
the first is zero and all higher entries vanish. Passing to \(A_\beta\)
preserves the resulting formula. The image of \(\gamma_{n+1}\) is
trivial and the image of \(\gamma_n\) is additive. The factorization
of \(f\) from Lemma~\ref{lem:sep} proves \eqref{eq:read}.
A surviving term has length \(|\beta|\) after its first letter is
removed, so its remaining multiweight must be exactly \(\beta\).
\end{proof}

\subsection{A single finite group}

It is convenient to realize all evaluations and their substitutions
in one group. Let \(\mathcal G\) be the family of affine groups just
constructed. In the finite product
\[
                  \prod_{G\in\mathcal G}\ \prod_{t\in G^4}G
\]
let \(b_i\) have entry \(t_i\) in the factor indexed by \((G,t)\).
Put \(B=\langle b_1,b_2,b_3,b_4\rangle\).
This group is a quotient of \(R\). A relation on the \(b_i\) holds
on every tuple in every group of the family. Replacing its variables
by words preserves that property. Hence all substitutions act on
\(B\), and Lemma~\ref{lem:D} applies to \(\gr B\).
Projection onto a factor gives the functionals of
Lemma~\ref{lem:trans} on \(L_n(B)\). The construction requires no
enumeration of the elements of this product.

\section{Independence in the lower central factors}\label{sec:lower}

Let \(U_n\) be the vector space with basis \(\mathcal B_n\), and let
\(U_\alpha\) be spanned by its words of multiweight \(\alpha\).
There is a surjection
\[
       q_n\colon U_n=\bigoplus_{|\alpha|=n}U_\alpha
                       \longrightarrow L_n(B).
\]
We call the elements of \(U_n^*\) rows. A row represents a
functional on the factor if it belongs to \(q_n^*L_n(B)^*\), or
equivalently if it vanishes on \(\ker q_n\).
If a row is a functional on the factor and is supported on
\(U_\alpha\), it vanishes on the projection of every relation to
this summand. Throughout the lower bound we allow
relations between different multiweights.

\subsection{The last factor}

\begin{proposition}\label{prop:top}
The map \(q_{20}\) is an isomorphism.
\end{proposition}
\begin{proof}
Use \(\beta=(6,6,4,3)\), mark \(d\), and denote the functional
\eqref{eq:read} by \(\ell\). It is supported on multiweight
\((6,6,4,4)\). Consider the four left-normed words
\[
\begin{array}{ccl}
 w & = & \word{baabbabbcccdcdddbaaa},\\
 t & = & \word{baaabbcbcccdcdddbaaa},\\
 u & = & \word{babcabbcccddcdddbaaa},\\
 v & = & \word{baabbcbcccddcdddbaaa}.
\end{array}
\]
The multiweights of \(w,t\) are \((6,6,4,4)\) and \((6,5,5,4)\).
Both \(u\) and \(v\) have multiweight \((5,5,5,5)\). Take one permutation of \(w\) for each of
the six distinct multiweights of its type, and one permutation of
\(t\) for each of the twelve of its type. Append \(u,v\).
These twenty words need not belong to \(\mathcal B_{20}\).

For the first six rows first undo the corresponding permutation and
then apply \(\ell\). For the next twelve rows undo the permutation,
substitute \(c+b\) for \(c\), and apply \(\ell\).
For the last two use the respective substitutions
\[
       (c,d)\longmapsto(c+a,d+b),\qquad
       (c,d)\longmapsto(c+b,d+a).
\]
All substitutions here are on \(L_1\), where addition is induced
by group multiplication. The first six rows pair diagonally on the
first six words and vanish on the others. Among words of the second
type the counts of \(a,d\) must already be \(6,4\) after undoing the
permutation. This singles out the corresponding word and excludes
\(u,v\). Hence the matrix is block lower triangular.

The diagonal blocks are
\begin{equation}\label{eq:small}
           4\,\mathrm{Id}_6,\qquad 2\,\mathrm{Id}_{12},\qquad
             \begin{pmatrix}4&4\\3&4\end{pmatrix}.
\end{equation}
To reproduce them, expand \(P_{sx}=P_sY_x-Y_xP_s\) for each word
under consideration. Keep monomials starting with \(d\), remove that
letter and take their signed sum of entries of \(f\).
For \(w\) this gives \(4\). For \(t\) sum the values after changing
each of the five occurrences of \(c\) in turn to \(b\), giving \(2\).
For \(u,v\) sum over the \(25\) choices of one \(c\) and one \(d\),
changing them to \(a,b\) in the first row and \(b,a\) in the second.
All other terms have the wrong multiweight.
The determinant of the last block is \(4\) in \(k\), so the rank is \(20\).
Since \(|\mathcal B_{20}|=20\), this proves the assertion.
\end{proof}

\subsection{Pulling back functionals}\label{sec:pull}

Suppose \(q_{n+1}\) is an isomorphism. Each coordinate in the basis
\(\mathcal B_{n+1}\) now gives a functional on the factor. Its pullback
under \(D_{i;yz}\) is a functional in weight \(n\). The matrix of this
map on the words of \(\mathcal B_n\) is computed from their defining
brackets by the derivation rule and \eqref{eq:rule}. It has multiweight
shift \(e_y+e_z-e_i\). Thus the pullback of one coordinate is supported
on just one multiweight. For further rows we use \eqref{eq:read} and
its images under permutations.

A transvection \(X_i\mapsto X_i+tX_j\) for \(i\ne j\) is induced by
\(x_i\mapsto x_i x_j^t\), fixing the other generators. Denote its
action on \(L_n(B)\) by \(\tau_{ij}(t)\).
On a multihomogeneous component, \(\tau_{ij}(t)\) is a sum of terms in
which some number \(r\) of occurrences of \(X_i\) are replaced by
\(X_j\). The term with \(r=1\) is the one we want. In characteristic
five it cannot be separated from the term with \(r=5\) by averaging
over \(t\), and the next lemma deals with that term. We use the lists
obtained in Proposition~\ref{prop:upper}. Inspection of those lists gives
\(\alpha_i\leq6\) for every retained word. This also follows for
nonzero Lie products from \cite[Theorem 1]{HNVL}.

For \(\alpha_i>0\) let \(\eta=\alpha-e_i+e_j\).
Define \(S_{ij}\colon U_\alpha\to U_\eta\) by summing the words
obtained by replacing just one \(X_i\) by \(X_j\), and reducing
them by \eqref{eq:rule}. An empty part denotes the zero space.
This definition refers to the literal basis words, with no assumption
that the operation by itself descends to the group factor.

\begin{lemma}\label{lem:subs}
Suppose every word in \(\mathcal B_n\) contains \(X_i\) at most six
times. Let \(h\) be a functional on the factor, supported on \(U_\eta\).
Suppose that the projection of \(\ker q_n\) onto
\(U_{\alpha+4e_i-4e_j}\) is zero, where a negative component also
denotes an empty part. Then \(hS_{ij}\), extended by zero off
\(U_\alpha\), is a functional on the factor.
\end{lemma}
\begin{proof}
Write \(h=\bar h q_n\). The row
\[
    \frac{1}{4}\sum_{t\in k^\times} t^{-1}\bar h\,\tau_{ij}(t)q_n
\]
vanishes on \(\ker q_n\).
A term with \(r\) replacements has coefficient \(t^r\). Averaging
retains precisely \(r\equiv1\pmod4\). The bound on the number of
occurrences leaves \(r=1,5\). Since the reductions preserve
multiweight, the first contribution comes from \(U_\alpha\) and
is \(hS_{ij}\). The second can come only from
\(U_{\alpha+4e_i-4e_j}\), on which every relation has zero projection
by hypothesis. The first contribution therefore vanishes separately
on every relation.
\end{proof}

To apply the lemma, maintain for each \(\alpha\) a row space
\(\Phi_\alpha\subseteq U_\alpha^*\), all of whose rows, extended by
zero, are functionals on the factor. As soon as
\(\Phi_\beta=U_\beta^*\), every relation has zero projection to
\(U_\beta\). This supplies the hypothesis of the lemma.
One computes \(S_{ij}\) by the recurrence
\[
 S_{ij}([p,x])=[S_{ij}(p),x]+\mathbf1_{x=X_i}[p,X_j]
\]
on the defining words, starting with the elementary replacement
on a letter.

\subsection{The descending calculation}

\begin{proposition}\label{prop:descent}
The maps \(q_n\) are isomorphisms for \(1\le n\le19\).
\end{proposition}
\begin{proof}
Start with Proposition~\ref{prop:top} and work downwards.
At each weight insert the coordinate pullbacks under the \(24\)
derivations. For each functional of Table~\ref{tab:data} at this
weight with all \(\beta_i>0\), use all four marks. For mark \(m\), evaluate
\eqref{eq:read} on the words of multiweight \(\beta+e_m\).
If \(\beta\) has a zero component, use all letter permutations and marks.
In this case the same test can detect both words omitting a letter
and words containing it once.

For the transvections run through the twelve ordered pairs \(i\ne j\).
For each admissible multiweight apply Lemma~\ref{lem:subs} to a basis
of the target row space and insert the resulting rows. Repeat until
there is no increase in rank. One may defer the tests with a zero
component until this process first stops and then repeat it.
The rank calculation in Table~\ref{tab:lower} uses this order.
Within each part a row is retained just when it has a nonzero
remainder modulo the previous rows.

\begin{table}[htbp]
\centering\small
\caption{Independent rows in the descending calculation.
The two middle columns separate the direct evaluations according
as all four components of \(\beta\) are positive or one is zero.}
\label{tab:lower}
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}
\toprule
\(n\)&Derivations&All positive&One zero&Transvections&Total\\
\midrule
19&96&3&0&49&148\\
18&408&0&0&0&408\\
17&1\,260&0&24&0&1\,284\\
16&2\,639&4&0&17&2\,660\\
15&4\,660&0&0&0&4\,660\\
14&7\,936&4&0&64&8\,004\\
13&10\,628&4&0&320&10\,952\\
12&14\,963&12&30&681&15\,686\\
11&16\,516&8&0&104&16\,628\\
\(1\)--\(10\)&24\,930&0&0&0&24\,930\\
\midrule
Total&84\,036&35&54&1\,235&85\,360\\
\bottomrule
\end{tabular*}
\end{table}

For example, at weight \(17\) the annihilators left after the
derivations have dimension one in each permutation of
\((6,6,5,0)\) and \((6,5,5,1)\), and vanish elsewhere.
For \(\beta=(5,5,6,0)\), marking a letter of count five gives the first
type, and marking the absent letter gives the second. The resulting
rows remove all \(24\) dimensions. At weight \(12\) the first closure under
transvections leaves \(36\) dimensions. They occur on the permutations
of \((6,6,0,0)\), \((6,5,1,0)\) and \((5,5,1,1)\), one on each.
The functional with \(\beta=(5,5,1,0)\) removes the \(30\) dimensions of
the last two types. A second application of the transvections
removes the remaining six.
At each weight from \(10\) down to \(1\), the ranks from the
derivations alone are the individual \(d_n\) in
Theorem~\ref{thm:main}.

The totals in the last column equal \(\dim U_n\) in each weight.
Thus \(\ker q_n=0\) at each step. This argument uses all coordinates
of the possible relations, including those supported on several
multiweights.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:Lie}]
The epimorphisms
\[
        Q\longrightarrow W(4,5)\longrightarrow\gr R
                        \longrightarrow\gr B
\]
preserve degrees. In each degree the spanning bound on the left
equals the dimension on the right by Propositions~\ref{prop:top}
and~\ref{prop:descent}. All the maps are therefore isomorphisms.
In particular \(L_{20}(R)\) has dimension \(20\) and \(L_{21}(R)=0\).
By \eqref{eq:log},
\[
        \log_5 |R|=57\,244+28\,116+20=85\,380,
\]
where the first two summands count weights \(1\) to \(12\) and
\(13\) to \(19\), respectively. The epimorphism \(R\to B\) between
finite groups of the same order is an isomorphism.
\end{proof}

\section{Numerical checks and formalization}\label{sec:verification}

\subsection{The two numerical replays}

The two replays use the same C++ upper-bound source for expanding
brackets by Jacobi, enumerating the ordered partitions in \(K_9\)
and differentiating relations. The first replay uses batch
elimination and writes \path{lie.bin}. The second uses row-by-row
elimination and writes its own \path{spans.bin}. The uncapped replay
uses the same source and supplies \path{spans.bin} and
\path{pivots.txt} to the Lean check.

The replays use the same scalar tables and three-letter algebra.
The norm checks, the associative expansions used for marked
translations and the lower rank checks are separately implemented.
The lower rank programs use the same derivation and transvection
formulas. The first reads the upper program's derivation tables in
high weights and reconstructs the other maps from the bracket
reductions. The second reconstructs all these maps from its bracket
reductions.

For the ten functionals with all four components of \(\beta\) positive,
the second computation reads the same scalar values. With
\(Z_s=\sum_j c_j u_j\otimes z_j\) put
\[
 M(p,q,s,v)=\sum_j c_j f(u_jY_p z_jY_qY_v).
\]
Expansion of the \emph{last} letter gives
\begin{align*}
 M(p,q,sx,v)={}&M(xp,q,s,v)+M(p,xq,s,v)\\
               &+3M(x^2p,x^3q,s,v)+3M(x^3p,x^2q,s,v).
\end{align*}
The initial value is \(f(Y_{pqv})\) when \(s\) is empty.
The four indices are the separate lexicographic ranks of
\(p,q,\rev(s),v\) at fixed multiweights. Setting \(p=q=\varnothing\)
gives the required term in \eqref{eq:B}. The test passed for
\(31\,151\,361\,780\) equations in weight \(20\) and
\(9\,569\,996\,730\) equations for the other nine functionals.

For the two multiweights with a zero component the second computation
uses a three-generator algebra of dimension \(9\,555\).
Its input is a prefix-closed list of basis words, including the empty
word, and the matrices of right multiplication by the three letters.
The matrix assigned to a letter sends a basis word to its extension
whenever that extension is a basis word. The check constructs left
multiplication by \(Y_i\) on a basis word \(s\) by starting at \(Y_i\)
and successively multiplying on the right by the letters of \(s\).
It verifies that all left and right multiplications by generators
commute and that \(Y_i^4=0\). This suffices: the kernel of evaluation from
the free associative algebra at the empty word is a right ideal.
Commutation makes it stable also under left multiplication by the
generators, proving that the matrices describe an associative quotient.

The basis multiweights are bounded by \((5,5,6)\). Each transition
adds the multiweight of its letter and may further increase positive
components by four. These conditions are checked on the matrices.
The vector test evaluates \(B_s\) in the algebra itself for all
nonempty words in this range. To see the recursion, write
\(V(t,s)=\sum_j c_j u_jY_t z_j\). Then
\begin{align*}
 V(t,sx)={}& V(xt,s)+V(t,s)Y_x\\
            &+3V(x^2t,s)Y_x^3+3V(x^3t,s)Y_x^2,\qquad
 V(t,\varnothing)=Y_t .
\end{align*}
All tests gave zero for \(B_s\). Counting the empty word, the
calculation used \(6\,529\,445\) words. The argument of
Lemma~\ref{lem:sep} now gives the fourth-power condition directly in
this algebra. The checked algebra is a quotient of
\(A_{(5,5,6,0)}\) because it satisfies the truncation and norm
relations, so its affine tests apply to \(B\).
The span of basis words of length at least \(j\) contains
the \(j\)-th power of its augmentation ideal. Thus the coordinates
of length \(j-1\) on translations give linear tests in weight \(j\).

With all permutations and marks the successive ranks for three
generators, compared with the same Lie upper calculation in rank
three, are
\[
  3,\ 3,\ 8,\ 18,\ 30,\ 71,\ 132,\ 240,\ 411,\ 486,\ 453,\
  278,\ 87,\ 48,\ 8,\ 3,\ 3 .
\]
The upper list in weight \(18\) is empty. This recovers the order
\(5^{2282}\) and class \(17\). For four generators one can send a
fourth letter either to the identity or to a pure translation.
Setting one letter equal to the identity also gives a projection
onto the three-generator factor in that weight. If the number of
spanning words omitting this letter equals the rank in three
generators, their images are independent and all other words map
to zero. This proves that the corresponding coordinates vanish on
every relation. With these tests the direct contributions in
weights \(11,12,17\), including the positive multiweights, become
\(20,106,24\). The transvections supply respectively \(92,617,0\)
more dimensions.

The second rank computation keeps a basis of a space \(K_\alpha\)
containing the projection of \(\ker q_n\) onto \(U_\alpha\).
Initially \(K_\alpha=U_\alpha\). A direct test intersects \(K_\alpha\)
with a kernel. A map \(S\colon U_\alpha\to U_\eta\) as in
Lemma~\ref{lem:subs} replaces \(K_\alpha\) by
\(K_\alpha\cap S^{-1}(K_\eta)\) when the other possible source has
zero space. The derivations are reconstructed from the bracket rules.
Every \(K_\alpha\) became zero. Both numerical lower replays
use upper tables with the restriction from \cite[Theorem 1]{HNVL},
which says that a Lie product
in the free 4-Engel Lie algebra of characteristic five is zero
if a generator occurs more than six times. The omitted columns were
treated as zero products when forming \eqref{eq:lift}. This reduces
the last two column counts in Table~\ref{tab:upper} from \(592,80\)
to \(436,56\), without changing the retained lists. The twenty
functionals used in Proposition~\ref{prop:top} also gave rank \(20\)
on the twenty words retained by this computation.

\subsection{The formal statement}

The formal theorem is \texttt{R45.exact\_R45 : R45.Exact}.
It proves the order and class in the following finite-group formulation. A
generating tuple of length four may have repetitions and may contain
the identity. Every finite group \(G\) with such a generating tuple
and satisfying \(g^5=1\) for every \(g\in G\) satisfies
\[
                  |G|\leq 5^{85380},\qquad \gamma_{21}(G)=1.
\]
There exists such a finite group \(G\) with
\[
       |G|=5^{85380},\qquad \gamma_{21}(G)=1,\qquad \gamma_{20}(G)\ne1 .
\]
These two assertions characterize the order and class of
\(R(4,5)\). A group attaining the bound is its quotient and the
orders must agree. Equivalently, the maximal-index argument in
Section~\ref{sec:laws} applies directly to the displayed finite bound.

The formal proof establishes spanning relations on all factors and
independence for one finite group. It uses the twelve scalar
functionals of Table~\ref{tab:data}. The upper check covers every
column before reduction. A proposed expression for a product is
accepted only if subtracting it from the column gives a row that
reduces to zero by verified relations. At weights eight and nine the
formal expansion of brackets also uses explicit rows
\([p,q]+[q,p]=0\). In particular neither the pivot choices nor an
external rank computation enter as hypotheses.

The lower check evaluates the full substitution \(X_i\mapsto X_i+X_j\).
To select inputs with \(i\)-th count congruent to \(r\) modulo four
it uses the endomorphism \(\sigma_i\) induced by
\(x_i\mapsto x_i^2\). The operator on rows is
\[
                 h\longmapsto
                 \frac14\sum_{s=0}^3 2^{-rs}h\,\sigma_i^s .
\]
It acts as stated since a word with \(i\)-th count \(k\) has eigenvalue
\(2^k\). This retains the contributions of one and five replacements
together. The calculation checks membership in the row space for
each functional used in a pullback and finally reduces all coordinate
rows to zero. The dimension table follows because the individual
upper bounds sum to the logarithm of the attained order.
The identification of the relatively free Lie algebra in
Theorem~\ref{thm:Lie} is proved in the paper, using the uncapped
calculation of Section~\ref{sec:upper}, and is outside the Lean
formalization.

The proof uses compiler-backed evaluation of closed Boolean expressions.
Its axiom report lists \texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}, \texttt{Lean.ofReduceBool} and
\texttt{Lean.trustCompiler}. The last two make the correctness of
compiled evaluation part of the trust assumption.

\appendix
\section{Construction and format of the data}\label{app:input}

\subsection{Finding scalar functionals}

The search for the functionals is separate from the verification
in Proposition~\ref{prop:scalar}. We describe it to specify how to
regenerate the data. The equations \eqref{eq:norm} are linear in
\(f\), but even the largest single multiweight in Table~\ref{tab:data}
has more than \(10^9\) words. We first found smaller matrices for
evaluating candidate functionals.

In the four-letter calculation the allowed multiweights were
bounded by \((6,6,4,3)\). Starting with the empty word, form columns
for right extensions of retained words in increasing total degree.
Impose commutation of left and right multiplication, using the prefix
of each basis word to express its left products. In the homogeneous
calculation replace \(Z_i\) by \(Y_i\otimes1+1\otimes Y_i\). For
degrees up to eight use ordered products of four or eight Lie elements
as inputs to the homogeneous form of \eqref{eq:B}. For the map
\(Y_i\mapsto Y_i\otimes1+1\otimes Y_i\), Lie elements are primitive.
Their products can therefore be expanded by assigning each factor
to one of the two tensor positions. From degree nine onwards take
derivatives of previously found homogeneous relations with
\(Y_i\mapsto Y_yY_z-Y_zY_y\) and the other generators mapped to zero.
Elimination gives a list of \(206\,468\) words including the empty
word. This number is a size of the search space. We do not use it
as the dimension of \(A_\beta\).

Keep this list and the degree-one part of each multiplication.
If the expected output multiweight is \(\alpha\), allow further terms
of multiweights
\[
       \alpha+4e_1,\qquad \alpha+4e_2,\qquad
       \alpha+4e_1+4e_2 .
\]
Only positive components may be increased, and the result must
lie in the given range. The form of \eqref{eq:Z} suggests these
increments. The third and fourth components are too small to admit
one. Right extensions defining basis words are left unchanged.
For each of the first two increments, and then for their sum, solve
in increasing order of \(|\alpha|\). Commutation of the left and
right multiplications gives linear equations for the unknown
corrections, since a term involving a correction of the current
size followed by another letter uses a smaller input weight.
For the sum of the increments, terms involving both smaller
corrections are already known. Choose further independent equations
from the expansion of \(B_s\) to determine the remaining coefficients.
Only the resulting scalar values are used for the proof. In particular
the chosen equations need not generate all norm relations.

For a prescribed \(\beta\) take a column of coefficients on the basis
words of that multiweight and zero on the other basis words. If
\(R_i\) are the resulting right multiplication matrices, \(e\) is
the empty-word row and \(c\) is the column, the entry on \(s\) is
\(eR_s c\). Evaluate prefixes from \(e\) and suffixes backwards
from \(c\), and pair them at the middle of the word.
For \(\beta=(6,6,4,3)\) use the first unit column of the top component.
For the other nine functionals with all components positive use
successive outputs modulo five of the 32-bit Mersenne Twister
\texttt{std::mt19937}, initialized separately with \(1129+j\)
for column number \(j\), starting at zero within each multiweight.

The two remaining functionals use the three-letter algebra of
Section~\ref{sec:verification}. Its basis is bounded by \((5,5,6)\).
Take the coordinate columns numbered \(7194\) and \(9552\), with
the empty word numbered zero. They have multiweights \((5,5,1)\)
and \((5,5,6)\). Extend the resulting scalar functions by zero on
words involving \(d\). The use of a zero component allows the
marking in \eqref{eq:mark} even though the corresponding linear
generator is the identity.

\subsection{Addresses and checks}

Number the words of multiweight \(\alpha\) in lexicographic order
starting at zero. The address of \(xs\) is
\[
 \operatorname{pos}_\alpha(xs)=
 \sum_{\substack{y<x\\\alpha_y>0}}N(\alpha-e_y)
        +\operatorname{pos}_{\alpha-e_x}(s),
 \qquad \operatorname{pos}_0(\varnothing)=0 .
\]
There is one byte per position. The raw coefficients are \(0,\ldots,4\).
For example the functional used at weight \(20\) has the following
four arrays.
\[
\begin{array}{cr}
\toprule
\alpha&N(\alpha)\\
\midrule
(6,6,4,3)&1\,629\,547\,920\\
(2,6,4,3)&6\,306\,300\\
(6,2,4,3)&6\,306\,300\\
(2,2,4,3)&69\,300\\
\bottomrule
\end{array}
\]
Only the first array enters the evaluations in \eqref{eq:small}.
All four are needed for \eqref{eq:norm}. The formal computation
encodes an entry \(c\) by the single byte \(50+c\). It reads this byte
modulo five. The largest arrays are divided into consecutive pieces
of at most \(2^{25}\) bytes. After reassembling the pieces, comparison
with the encoded entries, including fresh projections of the
three-letter algebra, gave equality at all \(2\,179\,913\,012\)
positions.

For the upper calculation one can retain a certificate consisting
of the defining words, the reductions \eqref{eq:rule} and the
sources of the pivot rows. For example, a row of \eqref{eq:lift}
is specified by \((i,y,z)\), the index of \(p\) and the last letter
\(x\). For a Jacobi or a \(K_m\) row it suffices to supply the
indices of the arguments. The principal numerical checks are
that the parent and last letter describe each retained word, that
every bracket column occurs, and that every purported rule follows
from the reconstructed relations. For the lower calculation the
mappings used on rows can likewise be recorded. The numbers of
derivation rows, direct evaluations and transvection rows used below
weight \(20\) are respectively \(84\,036\), \(89\) and \(1\,235\).
The target row of a transvection must itself be obtainable from
previous rows. This condition prevents a circular use of independence.

\section{Reproduction and resource use}\label{app:replay}

\subsection{Input layout}

The programs, small data files and Lean source are available at
\url{https://github.com/feixukeji/restricted-burnside-4-5}.
The commands below start at the repository root. The numerical
sources are in \path{anc/code/}, the small inputs in \path{anc/data/},
the Lean source in \path{anc/lean/}, and reference outputs in
\path{anc/reference/}. The numerical programs require Bash, GCC with
C++20 support, Python~3, gzip, and GNU time on x86-64 Linux.
Set \texttt{R45\_WORK} to a writable directory for generated files.
The default is \path{work/} at the repository root. The formal proof
uses Lean~4.28.0 and the matching mathlib.

To run a small check and regenerate the scalar data, use
\begin{small}\begin{verbatim}
export R45_WORK="$PWD/work"
bash anc/reproduce.sh smoke
bash anc/reproduce.sh generate
\end{verbatim}\end{small}
The small check runs the upper calculation through weight~\(6\)
without a bound on letter counts. The second command constructs the
filtered multiplication data and extracts the weight~\(20\) functional
and the other nine four-letter functionals. The raw files for
\(\beta=(6,6,4,3)\) are written to \path{r45_lower/lift4/f6643/}
under \texttt{R45\_WORK}. File names give the four counts of \(\alpha\)
followed by \path{.f5}. The nine other inputs are written under
\path{r45_order/functional/}. Their directory names give the four
counts of \(\beta\) followed by the column number \(j\). For instance
\path{33321/3332.f5} contains the second functional for \((3,3,3,2)\).
The two functionals with zero fourth component are extracted during
Lean preparation from \path{anc/data/r45_lower/table3.txt.gz}.

\subsection{Checking the bounds}

With the same \texttt{R45\_WORK}, run
\begin{small}\begin{verbatim}
bash anc/reproduce.sh check
bash anc/reproduce.sh upper
\end{verbatim}\end{small}
The first command checks the affine certificates, the top pairing,
and the descent through weight~\(1\), using the smaller memory
replays. The second generates the columns, relations and reductions
of Table~\ref{tab:upper}, without a bound on letter counts. In
\path{upper/widths.tsv}, the dimension precedes the cumulative
dimension and column count. The last line gives \(0,85380,80\) in
those fields. The reductions are in \path{upper/spans.bin}. The file
\path{upper/pivots.txt} records the relation sources for each
multiweight, including those with no retained columns. These paths
are relative to \texttt{R45\_WORK}.

The second implementation in Section~\ref{sec:verification} runs with
\begin{small}\begin{verbatim}
bash anc/reproduce.sh independent
\end{verbatim}\end{small}
The weight~\(20\) replay writes \path{norm.log}, \path{upper.tsv} and
\path{pairing.tsv}. It recomputes all three matrices and compares them
with \path{anc/data/r45_lb_audit/pairing.tsv}. It obtains the first
list of words from Proposition~\ref{prop:top}, the second from the
upper replay, and the additional list from the archive. In that
order the determinants are \(4,4,1\). The descent replay writes
\path{comparison.tsv} and \path{ranks.log}. It reports zero remaining
dimensions in each lower weight and a total of \(85\,380\).
To regenerate and check the three-generator table separately, run
\verb|bash anc/reproduce.sh three|.

At weights \(11\) and \(12\), \texttt{check} and \texttt{independent}
both use the three-generator calibration and the maps that delete a
letter. At weight \(12\) they also use the thirty translation coordinates
for each multiweight of type \((5,5,1,1)\). Both replays test the two
positive-component tables at weight \(11\) and the three at weight
\(12\), and close the rows under transvections.

\subsection{Preparing and checking the formal proof}

After generating the coefficient files, use the following commands.
The preparation step reuses the uncapped upper output if available,
copies the Lean sources to the working directory, encodes the
coefficients, and generates the proof inputs.
\begin{small}\begin{verbatim}
bash anc/reproduce.sh lean-prepare
cd "$R45_WORK/lean"
lake exe cache get
export LEAN_NUM_THREADS=1
lake build R45.Check.Exact
lake env lean ProofAudit.lean
\end{verbatim}\end{small}
The Lean project pins the mathlib release and obtains its cache with
\texttt{lake exe cache get}. The generated arrays are in \path{Inputs/}.
The file \path{check/proof/hints.tsv} specifies the \(85\,360\) rows
of Table~\ref{tab:lower}. Its first field is the weight minus one.
At weight \(11\) the Lean calculation uses the two positive-component
tables and the pullbacks. At weight \(12\) it uses the three
positive-component tables and the single projection at \((5,5,1,0)\),
with a further closure under transvections. The three-generator
table supplies that projection during preparation. The Lean checks
at these two weights are \path{R45.Check.Rank10} and
\path{R45.Check.Rank11}. They can be built separately by passing
these targets to \texttt{lake build}, and both are included in
\path{R45.Check.Exact}.

The statement is in \path{R45/Statement.lean}. The index \(j\) of
\texttt{lowerCentralSeries} in mathlib means \(\gamma_{j+1}\).
The final declaration in \path{R45/Check/Exact.lean} has type
\begin{center}
\texttt{R45.exact\_R45 : R45.Exact}.
\end{center}
The proposition on the right is the conjunction of the universal
bound and attainment in Section~\ref{sec:verification}. The reference
axiom report is \path{anc/reference/lean/axioms.txt}.

\clearpage
\subsection{Resources}
\setlength{\belowcaptionskip}{4pt}

Table~\ref{tab:cost} gives user plus system CPU time and peak
resident memory. Each process used one core. Within a row we sum
the times and take the largest peak. The alternative checks overlap.
\begin{table}[!ht]
\centering\small
\caption{Generation and verification of the numerical data.}\label{tab:cost}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrr@{}}
\toprule
Calculation&CPU seconds&Peak GiB\\
\midrule
Upper bound, all bracket columns&413.37&0.74\\
Four-letter homogeneous multiplication matrices&650.17&4.56\\
Filtered corrections&411.59&1.91\\
Extraction of the weight \(20\) functional&60.35&3.55\\
Extraction of the other nine four-letter functionals&36.27&1.89\\
Two projections of the three-letter algebra&0.30&0.04\\
Comparison of encoded scalar entries&3.71&0.12\\
Norm equations in weight \(20\), recursion \eqref{eq:rec}&636.31&30.55\\
Norm equations for the other nine four-letter inputs&198.75&9.16\\
Selection of independent rows in weights \(19\) to \(1\)&19.10&2.96\\
\midrule
Second check of the weight \(20\) norm equations&1\,663.04&61.24\\
Second upper calculation for the last factor&621.18&0.74\\
Three full pairings of size \(20\)&42.27&1.50\\
Second norm checks of the other nine four-letter inputs&432.46&18.48\\
Second upper calculations in ranks three and four&626.85&0.74\\
Three-letter algebra and all lower pairings&45.69&2.99\\
\bottomrule
\end{tabular*}
\end{table}

The second replay used allocations of \(70\) GiB at weight \(20\)
and \(24\) GiB for the descent. The corresponding runs of the first
replay used \(40\) and \(12\) GiB. The peak for the norm tests occurs
when the right suffix is empty. For example, the two arrays of the
last-letter recursion at weight \(20\) then have a total of
\[
  \sum_{\alpha\in{\cal A}((6,6,4,3))}(2|\alpha|+1)N(\alpha)
                  =63\,944\,953\,380
\]
bytes, in addition to the scalar inputs and indices.

\begin{table}[!ht]
\centering\small
\caption{Lean builds. Elapsed seconds are summed over successful invocations.}\label{tab:lean}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Checks&Invocations&Seconds&Peak GiB\\
\midrule
Weight \(20\), all suffix lengths&19&19\,093.17&66.17\\
Weight \(19\), all suffix lengths&18&4\,496.89&15.36\\
Two three-letter functionals&1&447.24&0.77\\
Last pairing and two marked word tests&1&174.97&6.69\\
Upper relations and reductions&15&3\,682.26&4.09\\
Independence in weights \(19\) to \(1\)&19&2\,878.33&3.07\\
Final theorem with previous results compiled&1&41.94&2.17\\
\bottomrule
\end{tabular*}
\end{table}

The two empty-suffix checks in weights \(20\) and \(19\) used
\(3\,142.15\) and \(950.04\) CPU seconds respectively.
Table~\ref{tab:lean} includes the time to load or build dependencies.
It excludes failed attempts and repeated invocations that only reused
previous results. Some builds ran concurrently. The records do not
give an elapsed time for a clean build.

\begin{table}[!ht]
\centering\small
\caption{Resources by command. Disk figures are additional space
for each step, rounded for planning.}
\label{tab:command-cost}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\toprule
Command&Time&Peak GiB&Disk GiB\\
\midrule
\texttt{smoke}&under 1 CPU s\(^a\)&0.003&\(<0.01\)\\
\texttt{generate}&23 CPU min&9.16&6\\
\texttt{check}&17 CPU min&30.55&0.25\\
\texttt{upper}&7 CPU min&0.74&0.12\\
\texttt{independent}&58 CPU min&61.24&0.12\\
\texttt{three}&about 1.5 CPU min&0.70&0.03\\
\texttt{lean-prepare}&19.4 CPU s\(^b\)&2.96\(^b\)&2.3\\
\texttt{lake exe cache get}&network-dependent&--&7\\
\texttt{lake build R45.Check.Exact}&8.6 h\(^c\)&66.17&9\\
\texttt{lake env lean ProofAudit.lean}&--&--&log only\\
\bottomrule
\end{tabular*}

\smallskip\raggedright\footnotesize
The short command names refer to \path{bash anc/reproduce.sh}.
\(^{a}\) Calculation only, after compilation.
\(^{b}\) Timed projections and row selection, with the uncapped
upper data already available.
\(^{c}\) Sum of the elapsed times in Table~\ref{tab:lean}.
Dashes indicate quantities that were not separately measured.
\end{table}

Allow \(40\) GiB of memory for \texttt{check}, \(70\) GiB for
\texttt{independent}, and \(80\) GiB for the Lean build. Allow at least
\(25\) GiB of free disk space for generation and the full Lean replay.
The actual elapsed times depend on the machine and the build cache.

The archive in \path{anc/reference/} includes the full suffix
records for both numerical norm checks, the upper and lower rank
outputs, the three-generator calibration and the final Lean theorem
build and axiom report. It also includes the successful Lean builds
for every suffix at weights \(19\) and \(20\). The three weight
\(20\) matrices are in \path{anc/data/r45_lb_audit/pairing.tsv}.
\section*{Acknowledgments}
We thank Claude (Anthropic) and GPT (OpenAI) for their assistance with this work.

\end{document}